%% file: logconcave_n4.tex
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\dd}{\,\mathrm{d}}

\title[Reverse min-entropy inequality]{A sharp reverse min-entropy inequality for sums of independent log-concave random variables}
\author{Jean Philipp Donie}
\address{Hasso Plattner Institute, University of Potsdam, Potsdam, Germany}
\email{JeanPhilipp.Donie@student.hpi.uni-potsdam.de}

\begin{document}

\begin{abstract}
Let $X_1,\dots,X_n$ be independent real random variables with log-concave densities whose essential suprema are $M_1,\dots,M_n$. We prove that the density of $X_1+\dots+X_n$ has essential supremum at least that of $E_1/M_1+\dots+E_n/M_n$, where the $E_i$ are independent standard exponential variables. The exponential variables themselves attain the bound, so it is sharp for every choice of the $M_i$. The case $n=2$ is due to Fu and Li. The problem reduces to convolutions of asymmetric Laplace densities. Adding one factor at a time through a single-crossing property of reflected kernels settles $n=3$ but breaks down at $n=4$: we exhibit a three-factor kernel for which the property fails. Two facts replace that induction. First, a reflection lemma for two kernels turns all factors to one side at once. Second, the single-crossing property does hold for any number of asymmetric Laplace factors with a common orientation; this is proved by propagating the convexity of the score function to the right of the mode with a linear maximum principle. We also show that for an arbitrary log-concave density $h$ the supremum of $h*g_r$ is a log-concave function of the asymmetry parameter $r$ of an asymmetric Laplace density $g_r$ of fixed height, whether or not $h$ has the single-crossing property. The theorems have been checked in the Lean proof assistant.
\end{abstract}

\maketitle

\section{Introduction}

For a real random variable $X$ with density $f$ the \emph{min-entropy} is $h_\infty(X)=-\log\norm{f}$, where $\norm{\cdot}$ is the essential supremum. Rogozin's inequality \cite{Rogozin} (see also \cite{MMX}) says that, among independent variables $X_1,\dots,X_n$ with given min-entropies, the min-entropy of the sum is smallest when every $X_i$ is uniform on an interval. Without further assumptions there is no bound in the other direction. In the class of log-concave densities Fu and Li \cite{FuLi} found the largest value for two summands, attained by exponential variables, via symmetric decreasing rearrangement and majorisation (which does not iterate beyond two summands), and leave three or more summands open. We settle the question for any number of summands, with no relation assumed between the maxima. For the Shannon entropy, extremality of exponential variables among log-concave ones of given variance is known \cite{MNR}.

\begin{theorem}\label{thm:main}
Let $n\ge1$, let $f_1,\dots,f_n$ be log-concave probability densities on $\R$, put $M_i=\norm{f_i}$ and $e_i(x)=M_ie^{-M_ix}\mathbf 1_{x\ge0}$. Then
\begin{equation}\label{eq:main}
 \norm{f_1*\dots*f_n}\ \ge\ \norm{e_1*\dots*e_n}.
\end{equation}
\end{theorem}

Equivalently $h_\infty(X_1+\dots+X_n)\le h_\infty(E_1/M_1+\dots+E_n/M_n)$ for independent log-concave $X_i$ and independent standard exponential $E_i$. Taking $f_i=e_i$ shows that \eqref{eq:main} is sharp for all $M_1,\dots,M_n>0$. The right side of \eqref{eq:main} is the maximum of a hypoexponential density. If $M_1=\dots=M_n=M$ it is the maximum of a Gamma density, and \eqref{eq:main} reads
\begin{equation}\label{eq:gamma}
 \norm{f_1*\dots*f_n}\ \ge\ \frac{(n-1)^{n-1}e^{-(n-1)}}{(n-1)!}\,M .
\end{equation}
The constant is $e^{-1}$, $2e^{-2}$, $\frac92e^{-3}$ for $n=2,3,4$ and is asymptotic to $(2\pi n)^{-1/2}$. Rogozin's inequality bounds the same quantity from above by the maximum for $n$ uniform densities of height $M$, which is asymptotic to $(6/(\pi n))^{1/2}M$. In the log-concave class the supremum is therefore determined by $M$ and $n$ up to a factor that tends to $\sqrt{12}$. (The weaker bound $(12\sum_iM_i^{-2})^{-1/2}$ of the same order is elementary: $X_i$ has variance at most $M_i^{-2}$, and a density with variance $V$ has supremum at least $(12V)^{-1/2}$.)

The proof passes through the asymmetric Laplace densities. For $0\le r\le1$ and $w>0$ let
\begin{equation}\label{eq:g}
 g_r(u)=e^{-u/r}\mathbf 1_{u\ge0}+e^{u/(1-r)}\mathbf 1_{u<0},\qquad g_{r,w}(x)=\tfrac1w\,g_r(x/w),
\end{equation}
where $g_1(u)=e^{-u}\mathbf 1_{u\ge0}$ and $g_0(u)=e^{u}\mathbf 1_{u<0}$. This is the density of $w(rE-(1-r)E')$ with independent standard exponential $E,E'$; its supremum is $1/w$ and its mass on $[0,\infty)$ is $r$. We call $r$ the \emph{split} and $w$ the \emph{scale} of $g_{r,w}$, and say that $g_{r,w}$ \emph{leans to the right} if $r\ge\frac12$. Theorem~\ref{thm:main} is the case $B=1$ of the following statement combined with a reduction carried out in Section~\ref{sec:reduction}.

\begin{theorem}\label{thm:B}
Let $r_1,\dots,r_n\in[0,1]$, $w_1,\dots,w_n>0$ and $\max_i\max(r_i,1-r_i)\le B\le1$. Then
\begin{equation}\label{eq:B}
 \norm{g_{r_1,w_1}*\dots*g_{r_n,w_n}}\ \ge\ \norm{g_{B,w_1}*\dots*g_{B,w_n}}.
\end{equation}
\end{theorem}

\begin{remark}\label{rem:orientation}
Since $g_{1-B,w}(x)=g_{B,w}(-x)$ for almost every $x$, the convolutions $g_{B,w_1}*\dots*g_{B,w_n}$ and $g_{1-B,w_1}*\dots*g_{1-B,w_n}$ are mirror images of each other and have the same supremum, whatever the scales $w_i$. A lower bound by the minimum of the two norms is therefore the same statement as \eqref{eq:B}.
\end{remark}

For example, let $n=4$, $w_i=1$ and $r_i\in\{0,1\}$. The left side of \eqref{eq:B} depends only on the number $k$ of indices with $r_i=1$. It equals $\frac92e^{-3}\approx0.2240$ for $k\in\{0,4\}$, $\frac{2+\sqrt3}4e^{-(1+\sqrt3)/2}\approx0.2380$ for $k\in\{1,3\}$, and $\frac14$ for $k=2$.

\subsection*{Why an induction over single factors stops at four}
By a kernel we mean here a positive, continuous, log-concave and integrable function. For a kernel $h$ and a centre $y$ write
\begin{equation}\label{eq:D}
 D_yh(u)=h(y+u)-h(y-u),\qquad u\ge0 .
\end{equation}
We say that $h$ has \emph{property} (R) if for no $y$ does $D_yh$ pass from a positive to a negative value as $u$ increases; this means that the midpoints of the superlevel intervals move to the right as the level decreases (Remark~\ref{rem:midpoints}). If a kernel $h$ has property (R) and $\frac12\le b\le1$, then $r\mapsto\norm{h*g_{r,w}}$ attains its minimum over $[1-b,b]$ at $r=b$ (Lemma~\ref{lem:rotation}). Among three factors two lean the same way, and the convolution of two such factors, or its mirror image, has property (R). This gives \eqref{eq:B} for $n=3$, and is contained in the proof below. For $n=4$ one would need the property for three factors of mixed orientation, and there it is false.

\begin{proposition}\label{prop:fail}
Let $h=g_{1,1}*g_{1/10,1}*g_{1/10,1}$ and $y=-\frac{4699}{19000}$. Then
\[
 D_yh(\tfrac3{100})>0,\qquad D_yh(\tfrac1{10})<0,\qquad D_yh(45)>0 .
\]
In particular neither $h$ nor its mirror image has property {\rm(R)}.
\end{proposition}

We avoid mixed kernels altogether. Let $A$ be the convolution of the factors leaning to the right, and write that of the others as $\check C$, the mirror image of a kernel $C$ all of whose factors lean to the right. Lemma~\ref{lem:two} shows that $\norm{A*\check C}\ge\norm{A*C}$, provided $A$ and $C$ have property (R). Proposition~\ref{prop:co} says that they do, for any number of factors. After this single step all factors lean to the right, every product of some of them has property (R), and the splits can be moved to $B$ one at a time.

\subsection*{End points without property {\rm(R)}}
Proposition~\ref{prop:fail} limits a method, not the inequality. It leaves open whether, for a kernel $h$ without property (R), the minimum of $r\mapsto\norm{h*g_{r,w}}$ over $[1-b,b]$ could be attained only at interior points. This never happens.

\begin{theorem}\label{thm:end}
Let $h$ be a log-concave probability density on $\R$ and $w>0$. Then $r\mapsto\norm{h*g_{r,w}}$ is log-concave on $[0,1]$: for $r_0,r_1,t\in[0,1]$,
\begin{equation}\label{eq:end}
 \norm{h*g_{(1-t)r_0+tr_1,w}}\ \ge\ \norm{h*g_{r_0,w}}^{1-t}\norm{h*g_{r_1,w}}^{t}.
\end{equation}
In particular $r\mapsto\norm{h*g_{r,w}}$ is quasi-concave on $[0,1]$, so for $0\le r_0\le r\le r_1\le1$ one has $\norm{h*g_{r,w}}\ge\min\bigl(\norm{h*g_{r_0,w}},\norm{h*g_{r_1,w}}\bigr)$.
\end{theorem}

Equivalently, the min-entropy $r\mapsto h_\infty(X+Y_r)$ is convex on $[0,1]$ when $X\sim h$ and $Y_r\sim g_{r,w}$ are independent. If $h$ is uniform on an interval, both sides of \eqref{eq:end} are equal for all $r_0,r_1,t$. The proof of Theorem~\ref{thm:main} does not use Theorem~\ref{thm:end}.

\subsection*{Related recent work}
For independent copies $X,X'$ of a log-concave variable, the sharp upper bound for the Shannon entropy of $X+X'$ is proved in \cite{KyDang}, with linear stability relative to exponential laws for $X+X'$ and $X-X'$. Sharp upper bounds for the R\'enyi entropies of order at least $1$ of weighted differences $aX-bX'$ of independent copies of a log-concave vector are proved in \cite{HZZZ}, and extended to higher-order weighted differences in \cite{Pandis}. Fu and Li \cite{FuLi2} bound the entropy increments of weighted sums of independent copies by a transfer to convolution inequalities for convex bodies, and prove a sharp R\'enyi inequality for weighted differences of independent log-concave vectors with possibly different distributions. Quantitative forms of min-entropy power inequalities, which bound the min-entropy of a sum from below, are given in \cite{BRT}. None of these papers treats sums of three or more log-concave variables with different distributions and arbitrary unequal maxima.

\subsection*{What has been machine-checked}
Theorem~\ref{thm:main}, its sharpness, Theorem~\ref{thm:B}, Proposition~\ref{prop:fail} and Theorem~\ref{thm:end} are formalised in Lean~4 \cite{Lean4} on top of Mathlib \cite{Mathlib}, together with every lemma used in their proofs. Section~\ref{sec:formal} lists the correspondence and the exact scope. The numerical experiments of Section~\ref{sec:numerics} are not part of any proof.

\section{Reduction to asymmetric Laplace densities}\label{sec:reduction}

This section contains no new idea. It records, for arbitrary $n$, the comparison of a log-concave density with the asymmetric Laplace density having the same maximum and the same mass on each side of the mode. We read $e^{-\alpha/0}$ as $0$ for $\alpha>0$ and as $1$ for $\alpha=0$.

\begin{lemma}\label{lem:quantile}
Let $f$ be a log-concave probability density with $\norm f=M=1/w$ and distribution function $F$. There are $d\in\R$ and $r\in[0,1]$ with $F(d)=1-r$ such that the following holds for the distribution function $G$ of $g_{r,w}$. Let $s=0$, $T=d$, or let $s\in\R$ with $0<G(s)<1$ and $F(T)=G(s)$. Then
\begin{equation}\label{eq:quantile}
 F(T+\alpha)\ge G(s+\alpha)\quad\text{and}\quad F(T-\beta)\le G(s-\beta)\qquad(\alpha,\beta\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Changing $f$ on a null set we may assume that $f$ is upper semicontinuous, so that $f(d)=M$ for some $d$. Put $r=1-F(d)$. Log-concavity gives $f(x+v)f(d)\le f(x)f(d+v)$ for $x\ge d$, $v\ge0$. Integration over $v\ge0$ yields $M(1-F(x))\le r f(x)$, that is, $-(\log(1-F))'\ge M/r$ on the part of the support to the right of $d$. Hence
\begin{equation}\label{eq:tails}
 1-F(x+\alpha)\le(1-F(x))e^{-M\alpha/r}\quad(x\ge d),\qquad F(x-\beta)\le F(x)e^{-M\beta/(1-r)}\quad(x\le d),
\end{equation}
the second inequality following in the same way. For $G$ and $d=0$ both hold with equality. Note that $F$ is strictly increasing where $0<F<1$. Consider the first inequality in \eqref{eq:quantile}. If $s\ge0$ then $F(T)=G(s)\ge1-r$, so $T\ge d$ and the claim is \eqref{eq:tails}. If $s+\alpha\le0$ and $T+\alpha\ge d$, then $F(T+\alpha)\ge1-r\ge G(s+\alpha)$; if $s+\alpha\le0$ and $T+\alpha<d$, then \eqref{eq:tails} with $x=T+\alpha$ gives $F(T+\alpha)\ge F(T)e^{M\alpha/(1-r)}=G(s+\alpha)$. If $s<0<s+\alpha$, the previous case gives $F(T-s)\ge1-r$, hence $T-s\ge d$, and \eqref{eq:tails} with $x=T-s$ gives $1-F(T+\alpha)\le re^{-M(s+\alpha)/r}=1-G(s+\alpha)$. The second inequality is the mirror image of the first.
\end{proof}

\begin{lemma}\label{lem:replace}
Let $h$ be a bounded unimodal probability density, and let $f,r,w$ be as in Lemma~\ref{lem:quantile}. Then $\norm{h*f}\ge\norm{h*g_{r,w}}$.
\end{lemma}

\begin{proof}
Let $c$ be a mode of $h$. For $0<\lambda<\sup h$ the set $\{h>\lambda\}$ is an interval whose closure contains $c$. Fix $x$ and put $s=x-c$. Up to end points, $\{t:h(x-t)>\lambda\}$ is an interval $[s-\beta_\lambda,s+\alpha_\lambda]$ with $\alpha_\lambda,\beta_\lambda\ge0$, so
\[
 (h*g_{r,w})(x)=\int_0^{\sup h}\bigl(G(s+\alpha_\lambda)-G(s-\beta_\lambda)\bigr)\dd\lambda .
\]
If $0<G(s)<1$ choose $T$ with $F(T)=G(s)$; by \eqref{eq:quantile} the integral is at most $\int_0^{\sup h}(F(T+\alpha_\lambda)-F(T-\beta_\lambda))\dd\lambda=(h*f)(c+T)$. If $G(s)=0$, then $r=1$ and $s\le0$, and the integrand does not decrease when $s$ is replaced by $0$; take $T=d$. The case $G(s)=1$ is symmetric.
\end{proof}

A convolution of log-concave densities is log-concave \cite{Prekopa}, hence unimodal, and it is bounded. Applying Lemma~\ref{lem:replace} to one factor at a time, with $h$ the convolution of the others, we obtain for $n\ge2$ splits $r_1,\dots,r_n\in[0,1]$ such that
\begin{equation}\label{eq:reduced}
 \norm{f_1*\dots*f_n}\ge\norm{g_{r_1,w_1}*\dots*g_{r_n,w_n}},\qquad w_i=1/M_i .
\end{equation}
For $n=1$ this is trivial. Since $g_{1,w_i}=e_i$, Theorem~\ref{thm:main} follows from Theorem~\ref{thm:B} with $B=1$.

\section{Two lemmas on right-skewed kernels}\label{sec:reflection}

Recall that a \emph{kernel} is a positive, continuous, log-concave and integrable function on $\R$; it tends to $0$ at $\pm\infty$. Recall also the definition \eqref{eq:D}.

\begin{definition}\label{def:R}
A function $h$ has property (R) if for all $y\in\R$ and $0<u<v$, $D_yh(u)>0$ implies $D_yh(v)\ge0$. A kernel is \emph{right-skewed} if it has property (R) and
\begin{equation}\label{eq:N}
 h(-u)\le h(u)\qquad(u\ge0).
\end{equation}
\end{definition}

\begin{remark}\label{rem:midpoints}
A kernel $h$ is strictly monotone on both sides of the interval where it attains its maximum, and $\{h\ge s\}=[x_-(s),x_+(s)]$ for $0<s\le\sup h$. \emph{Property {\rm(R)} holds if and only if the midpoint $\mathrm{mid}(s)=\frac12(x_-(s)+x_+(s))$ is a non-increasing function of $s$.} The function $\mathrm{mid}$ is continuous. If it is not non-increasing, there are $s'<s<\sup h$ and $y$ with $\mathrm{mid}(s')<y<\mathrm{mid}(s)$. Then $D_yh$ is positive at the half length of $\{h\ge s\}$ and negative at the larger half length of $\{h\ge s'\}$. Conversely, let $D_yh(u)>0>D_yh(v)$ with $u<v$, and choose levels $s$ between $h(y-u)$ and $h(y+u)$ and $s'$ between $h(y+v)$ and $h(y-v)$. Then $\mathrm{mid}(s)>y>\mathrm{mid}(s')$, and $s'<s$ because $y-u$ lies between the points $y-v$ and $y+u$.

Condition \eqref{eq:N} is a normalisation: a kernel with property (R) satisfies it after the translation that moves $\mathrm{mid}(\sup h)$ to $0$, since then $x_+(s)\ge-x_-(s)$ for all $s$. As suprema are not changed by translations, the two lemmas below apply to all kernels with property (R).
\end{remark}

If $h$ is a kernel, $y'\le y$, $u\ge0$ and $D_yh(u)\ge0$, then $D_{y'}h(u)\ge0$, because $h(y'-u)h(y+u)\le h(y'+u)h(y-u)$. With \eqref{eq:N} this gives, for a right-skewed kernel,
\begin{equation}\label{eq:leftcentre}
 D_yh(u)\ge0\qquad\text{for all }y\le0,\ u\ge0 .
\end{equation}

\begin{lemma}[Two-kernel reflection]\label{lem:two}
Let $f$ and $h$ be right-skewed and $\check h(t)=h(-t)$. For every $y\in\R$ there is $x\in\R$ with
\[
 (f*h)(y)=\int f(y-t)h(t)\dd t\ \le\ \int f(x+t)h(t)\dd t=(f*\check h)(x).
\]
Hence $\norm{f*\check h}\ge\norm{f*h}$.
\end{lemma}

\begin{proof}
Let $c\in\R$. Substituting $t=c+u$ and using that $u\mapsto f(y-c+u)-f(y-c-u)$ is odd,
\begin{equation}\label{eq:identity}
 \int f(y-2c+t)h(t)\dd t-\int f(y-t)h(t)\dd t=\int_0^\infty D_{y-c}f(u)\,D_ch(u)\dd u .
\end{equation}
It remains to find $c$ for which the integrand is non-negative. Let
\begin{align*}
 P&=\{c:\ D_{y-c}f(u)>0>D_ch(u)\text{ for some }u>0\},\\
 N&=\{c:\ D_{y-c}f(u)<0<D_ch(u)\text{ for some }u>0\}.
\end{align*}
Both sets are open. They are disjoint: if $u$ witnesses $c\in P$ and $v$ witnesses $c\in N$, then $u<v$ contradicts (R) for $f$ and $v<u$ contradicts (R) for $h$. By \eqref{eq:leftcentre}, $0\notin P$ and $y\notin N$. Since $\R$ is connected, $P\cup N\ne\R$, and any $c\notin P\cup N$ has the required property.
\end{proof}

\begin{lemma}[Rotation]\label{lem:rotation}
Let $h$ be right-skewed, $w>0$, $\frac12\le b\le1$ and $1-b\le r\le b$. Then $\norm{h*g_{r,w}}\ge\norm{h*g_{b,w}}$.
\end{lemma}

\begin{proof}
We may assume $b>\frac12$. Since $g_r=\int_0^\infty e^{-\tau}\mathbf 1_{[-(1-r)\tau,\,r\tau]}\dd\tau$ almost everywhere,
\begin{equation}\label{eq:layer}
 (h*g_{r,w})(x)=\frac1{w^2}\int_0^\infty e^{-T/w}\,H_T\bigl(x-(r-\tfrac12)T\bigr)\dd T,\qquad H_T(z)=\int_{z-T/2}^{z+T/2}h .
\end{equation}
Fix $x$ and put $y(T)=x-(b-\frac12)T$. Consider the sets of $T\ge0$ for which $D_{y(T)}h(u)>0$ for some $u\in(0,T/2)$, respectively $D_{y(T)}h(u)<0$ for some $u>T/2$. They are relatively open in $[0,\infty)$ and disjoint by (R). The first does not contain $0$, and by \eqref{eq:leftcentre} the second does not contain any $T$ with $y(T)\le0$. Since $[0,\infty)$ is connected, there is $T_0\ge0$ in neither. With $y=y(T_0)$,
\begin{equation}\label{eq:turn}
 D_yh(u)\le0\ \ (2u<T_0),\qquad D_yh(u)\ge0\ \ (2u>T_0).
\end{equation}
Let $x'=y+(r-\frac12)T_0$. The windows in \eqref{eq:layer} for $(x,b)$ and $(x',r)$ have midpoints $y+(b-\frac12)(T_0-T)$ and $y+(r-\frac12)(T_0-T)$. Put $\delta=(b-\frac12)|T_0-T|$, so $\delta\le\frac12|T_0-T|$ and the second midpoint lies in $[y-\delta,y+\delta]$. From
\[
 H_T(y+\delta)-H_T(y-\delta)=\int_{T/2-\delta}^{T/2+\delta}D_yh(v)\dd v
\]
and \eqref{eq:turn} (for $T/2-\delta<0$ note that $v\mapsto D_yh(v)$ extends to an odd function) we see that the first midpoint is the end point of $[y-\delta,y+\delta]$ at which $H_T$ is smaller: for $T<T_0$ it is $y+\delta$, and the integral is $\le0$ as $T/2+\delta\le T_0/2$; for $T>T_0$ it is $y-\delta$, and the integral is $\ge0$ as $T/2-\delta\ge T_0/2$. Since $H_T$ is log-concave, hence quasi-concave, its value at the second midpoint is at least that minimum. Integrating over $T$ gives $(h*g_{b,w})(x)\le(h*g_{r,w})(x')$.
\end{proof}

\section{Any number of factors leaning to the right}\label{sec:co}

\begin{proposition}\label{prop:co}
Let $\frac12\le r_i<1$ and $w_i>0$ for $i=1,\dots,n$. Then $g_{r_1,w_1}*\dots*g_{r_n,w_n}$ is right-skewed.
\end{proposition}

For $0<r<1$ write $\lambda=1/(rw)$ and $\mu=1/((1-r)w)$ for the right and left rates of $g=g_{r,w}$, and
\[
 \theta(g)=\tfrac12(\mu-\lambda),\qquad c(g)=\tfrac12(\lambda+\mu).
\]
Then $e^{-\theta(g)x}g(x)=\frac1w e^{-c(g)|x|}$: the exponential tilt by $\theta(g)$ makes $g$ symmetric, and $g$ leans to the right exactly when $\theta(g)\ge0$. Since tilts commute with convolution, adding the factor $g$ to a kernel $f$ amounts, after the tilt, to the smoothing
\begin{equation}\label{eq:smooth}
 F\longmapsto H(x)=\int e^{-c|x-t|}F(t)\dd t,\qquad H''=c^2H-2cF .
\end{equation}

\subsection{Symmetric smoothing preserves (R)}

\begin{lemma}\label{lem:sm}
Let $F$ be continuous with $F(x)\to0$ as $|x|\to\infty$, and let $H$ be given by \eqref{eq:smooth}. If $F$ has property {\rm(R)}, so has $H$. If $D_yF\ge0$ on $(0,\infty)$ for some $y$, then $D_yH\ge0$ on $(0,\infty)$.
\end{lemma}

\begin{proof}
Fix $y$, put $D=D_yH$ and $\widetilde D=D_yF$. Then $D''=c^2D-2c\widetilde D$ on $(0,\infty)$, $D(0)=0$ and $D(u)\to0$ as $u\to\infty$. At an interior local maximum with positive value $D''\le0$, hence $\widetilde D>0$; at an interior local minimum with negative value $\widetilde D<0$. Suppose $D(u)>0>D(v)$ with $0<u<v$. The maximum of $D$ over $[0,v]$ is positive and attained at some $x_1\in(0,v)$, and the minimum over $[x_1,\infty)$ is negative and attained at some $x_2>x_1$. Then $\widetilde D(x_1)>0>\widetilde D(x_2)$, contradicting (R) for $F$. If $\widetilde D\ge0$ and $D(v)<0$, the minimum of $D$ over $[0,\infty)$ gives a contradiction in the same way.
\end{proof}

\subsection{Propagation of convexity of the score}

\begin{lemma}\label{lem:prop}
Let $F>0$ be continuous and vanish at $\pm\infty$, and let $H$ be given by \eqref{eq:smooth}. Let $H'(m)=0$, and suppose that on $[m,\infty)$ the function $F$ is three times differentiable (at $m$ from the right) with
\[
 F'\le0,\qquad(\log F)''\le0,\qquad(\log F)'''\ge0 .
\]
Then $(\log H)''\le0$ and $(\log H)'''\ge0$ on $[m,\infty)$.
\end{lemma}

(The score of a density $F$ is $(\log F)'$.) The proof uses an elementary maximum principle: \emph{if $z$ is twice differentiable and $z''\le az'+bz$ on $[m,X]$ with functions $a$ and $b>0$, if $z(m)<0$ implies $z'(m)\le0$, and if $z(X)<0$ implies $z'(X)>0$, then $z\ge0$.} Indeed, at a point where a negative minimum is attained one has $z'=0$ (at $m$, $z'\ge0$ by minimality and $z'\le0$ by assumption; the point $X$ is excluded), hence $z''\le bz<0$, which contradicts minimality.

\begin{proof}[Proof of Lemma~\ref{lem:prop}]
Put $f=2cF$, so that $H''=c^2H-f$. We first work on a compact interval $[m,X]$ with an arbitrary positive solution $h$ of $h''=c^2h-f$ satisfying $h'(m)=0$ and
\begin{equation}\label{eq:robin}
 (h'(X)+ch(X))\,(cf(X)-f'(X))=f(X)^2 .
\end{equation}
This is the relation which holds when $f$ continues beyond $X$ as an exponential and $h$ decays. Write
\[
 \psi=\frac{h'}h,\quad \chi=\frac{f'}f,\quad\rho=\frac fh,\quad\kappa=-\psi'=\rho-c^2+\psi^2,\quad q=\chi-\psi,\quad q_*=\frac{2\psi\kappa}\rho,\quad n=q_*-q .
\]
Then $\rho'=\rho q$ and $\kappa'=-\rho n$, so $(\log h)'''=\rho n$. Let $\ell=-f'(X)/f(X)\ge0$. By \eqref{eq:robin}, at $X$,
\begin{equation}\label{eq:endpoint}
 \psi+c=\frac{\rho}{c+\ell}>0,\qquad\kappa=(\psi+c)(\psi+\ell),\qquad\rho n=(\psi+c)(\psi+\ell)(2\psi+c+\ell).
\end{equation}

\emph{Step 1: $\kappa\ge0$.} The function $W=h'^2-hh''=\kappa h^2$ satisfies $W'=hf'-fh'$ and
\[
 W''=(\chi+\psi)W'+\rho W+fh\,\chi'\le(\chi+\psi)W'+\rho W .
\]
Here $W'(m)=h(m)f'(m)\le0$, and $fW=-(h'+ch)W'$ at $X$, so $W(X)<0$ would force $W'(X)>0$. Hence $W\ge0$. Consequently $\psi'\le0$ and $\psi\le\psi(m)=0$.

\emph{Step 2: $q\le0$.} We have $q''=\rho q+\chi''-2\psi\kappa$, so $z=-q$ satisfies $z''\le\rho z$. Moreover $z(m)=-\chi(m)\ge0$, and $z(X)=\psi+\ell\ge0$ by \eqref{eq:endpoint} and Step~1.

\emph{Step 3: $n\ge0$.} From $\psi'=-\kappa$, $\kappa'=-\rho n$ and $\rho'=\rho q$ we get $q'=\chi'+\kappa$,
\[
 q_*'=-\frac{2\kappa^2}\rho-2\psi n-q_*q,\qquad
 n''=(\rho+6\kappa)n+\frac{2\kappa^2}\rho\,q-2\psi n'-q_*'q-q_*q'-\chi''.
\]
Inserting $q'=q_*'-n'$ and then the formula for $q_*'$ gives
\begin{equation}\label{eq:key}
 -n''+(q_*-2\psi)n'+\bigl(\rho+6\kappa+2\psi(q+q_*)\bigr)n=\chi''-\frac{2\kappa^2}{\rho}\,q-(q+q_*)\Bigl(\frac{2\kappa^2}\rho+q_*q\Bigr).
\end{equation}
As $\psi,q,q_*\le0\le\kappa,\chi''$, the right side is non-negative and the coefficient of $n$ is at least $\rho>0$. At the end points $n(m)=-\chi(m)\ge0$, and $n(X)\ge0$ by \eqref{eq:endpoint} and Step~1. Hence $n\ge0$, that is, $(\log h)'''\ge0$ on $[m,X]$.

\emph{Step 4: removal of the end condition.} For $X>m$ let $h_X=H+\varepsilon_X\cosh(c(x-m))$, which solves the same equation with $h_X'(m)=0$, and choose $\varepsilon_X$ so that \eqref{eq:robin} holds. Since $H'+cH=2cR$ with $R(x)=\int_0^\infty e^{-cs}F(x+s)\dd s$, this means
\[
 \varepsilon_Xe^{c(X-m)}=2\Bigl(\frac{F(X)^2}{cF(X)-F'(X)}-R(X)\Bigr).
\]
Log-concavity of $F$ on $[X,\infty)$ gives $F(X+s)\le F(X)e^{sF'(X)/F(X)}$, and therefore
\[
 R(X)\le\frac{F(X)^2}{cF(X)-F'(X)}\le\frac{F(X)}c .
\] Thus $0\le\varepsilon_X\le\frac2cF(X)e^{-c(X-m)}$, so $h_X>0$ and $\varepsilon_X\to0$. Steps 1--3 apply to $h_X$; letting $X\to\infty$ at a fixed point $x$ gives the claim for $H$.
\end{proof}

\subsection{All smaller tilts}

\begin{lemma}\label{lem:tilt}
Let $\phi:\R\to\R$ be concave and twice differentiable with $\phi(x)\to-\infty$ as $x\to\infty$, and let $\phi'(m)=0$. Suppose that $e^{\phi}$ has property {\rm(R)} and that $-\phi''$ is non-increasing on $[m,\infty)$. Then $e^{\phi(x)+\tau x}$ has property {\rm(R)} for every $\tau\ge0$.
\end{lemma}

\begin{proof}
Put $\psi=\phi'$ and $\kappa=-\phi''\ge0$. We first note that $\psi>0$ on $(-\infty,m)$: otherwise $\psi=0$ on some interval $[x,m]$, so $\kappa(m)=0$, hence $\kappa=0$ on $[m,\infty)$ and $\phi$ is constant there, which is impossible.

\emph{Chord inequality.} If $a<b$ and $\phi(b)\le\phi(a)$, then
\begin{equation}\label{eq:chord}
 2(\phi(b)-\phi(a))\le(b-a)(\psi(a)+\psi(b)).
\end{equation}
If $a\ge m$ this is the trapezoidal inequality for the convex function $\psi$ on $[a,b]$. If $b\le m$ the left side is $\le0$ and the right side is $\ge0$. Let $a<m<b$ and choose $t\in[m,b]$ with $\phi(t)=\phi(a)$. Property (R) for $e^\phi$ has two consequences. First,
\begin{equation}\label{eq:steeper}
 \psi(a)+\psi(t)\ge0 ,
\end{equation}
since otherwise $u\mapsto\phi(y+u)-\phi(y-u)$ with $y=\frac{a+t}2$ would pass from positive to negative at $u=\frac{t-a}2$. Secondly, $2m\le a+t$: if $a+t<2m$, take $y$ strictly between $\frac{a+t}2$ and $m$ and $u=\frac{t-a}2$; then $\phi(y+u)\le\phi(t)=\phi(a)<\phi(y-u)$, whereas $\phi(y+u')>\phi(y-u')$ for small $u'>0$ because $\psi(y)>0$, contradicting (R). Let $v=-\psi$ on $[m,\infty)$; it is concave, non-negative, with $v(m)=0$. The function
\[
 Z(x)=2(\phi(t)-\phi(x))-(x+t-2m)(v(x)-v(t)),\qquad x\ge t,
\]
has $Z(t)=0$ and $Z'(x)=\bigl(v(x)-(x-m)v'(x)\bigr)+\bigl(v(t)-(t-m)v'(x)\bigr)\ge0$, as $v'=\kappa$ is non-increasing. Thus $2(\phi(a)-\phi(b))\ge(b+t-2m)(v(b)-v(t))\ge(b-a)(v(b)-v(t))$, and \eqref{eq:steeper} gives $v(b)-v(t)\ge v(b)-\psi(a)$. This is \eqref{eq:chord}.

\emph{Conclusion.} Fix $y$ and let $\Gamma(s)=\phi(y+s)-\phi(y-s)+2\tau s$. Suppose $\Gamma(u)>0>\Gamma(v)$ with $0<u<v$, and let $s_0$ be the last point of $[u,v]$ with $\Gamma(s_0)\ge0$. For $s\in(s_0,v)$ we have $\phi(y+s)-\phi(y-s)<-2\tau s\le0$, so \eqref{eq:chord} applies and yields $\Gamma(s)\le s\,\Gamma'(s)$. Hence $\Gamma(s)/s$ is non-decreasing on $[s_0,v]$, which contradicts $\Gamma(s_0)\ge0>\Gamma(v)$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:co}}

Convolution is commutative, so we may order the factors such that $\theta_1\ge\theta_2\ge\dots\ge\theta_n\ge0$, where $\theta_k=\theta(g_{r_k,w_k})$. Let $h_k=g_{r_1,w_1}*\dots*g_{r_k,w_k}$. We prove by induction on $k$:
\begin{enumerate}
 \item[(a)] $h_k$ is a kernel, and $e^{-\theta_kx}h_k(x)\to0$ as $x\to-\infty$;
 \item[(b)] $e^{-sx}h_k(x)$ has property (R) for $0\le s\le\theta_k$;
 \item[(c)] $e^{\theta_ku}h_k(-u)\le e^{-\theta_ku}h_k(u)$ for $u\ge0$;
 \item[(d)] $h_k$ is three times differentiable on $[0,\infty)$ (at $0$ from the right), and at every $x\ge0$ with $(\log h_k)'(x)\le\theta_k$ one has $(\log h_k)''(x)\le0$ and $(\log h_k)'''(x)\ge0$.
\end{enumerate}
With $s=0$ in (b), and since (c) remains true when $\theta_k$ is replaced by a smaller number, this contains the proposition.

For $k=1$ write $\lambda\le\mu$ for the rates. Tilting by $s\in[0,\theta_1]$ replaces them by $\lambda'=\lambda+s\le\mu'=\mu-s$. For the tilted function $h$ and $y>0$ the difference $D_yh(u)$ is negative for $u\le y$ and has the sign of $(\mu'-\lambda')u-(\mu'+\lambda')y$ for $u>y$; for $y\le0$ it is non-negative. Hence (R) holds. In (c) there is equality, and on $[0,\infty)$ the logarithm is affine.

Let the claim hold for $k$, and put $\theta=\theta_{k+1}\le\theta_k$, $c=c(g_{r_{k+1},w_{k+1}})$ and $F(x)=e^{-\theta x}h_k(x)$. By (a) and $0\le\theta\le\theta_k$, $F$ is continuous, positive and vanishes at $\pm\infty$; by (b) it has property (R); by (c), $F(-u)\le F(u)$ for $u\ge0$. Up to a positive constant $e^{-\theta x}h_{k+1}(x)$ is the function $H$ in \eqref{eq:smooth}. By Lemma~\ref{lem:sm}, $H$ has property (R) and $H(-u)\le H(u)$, which is (c) for $k+1$; statement (a) is clear, log-concavity being preserved by convolution.

We have $H'(x)=c\int_0^\infty e^{-cs}D_xF(s)\dd s$. Hence $H'(0)\ge0$, and as $H>0$ tends to $0$ at infinity there is $m\ge0$ with $H'(m)=0$. We claim that the right derivative $F'(m)$ is $\le0$. Otherwise $F(m+u)>F(m)$ for small $u>0$, and log-concavity gives $F(m-u)\le F(m)^2/F(m+u)<F(m+u)$; so $D_mF>0$ near $0$, hence $D_mF\ge0$ on $(0,\infty)$ by (R), and $H'(m)>0$, a contradiction. Since $F$ is log-concave, $F'\le0$ on $[m,\infty)$; this means $(\log h_k)'\le\theta\le\theta_k$ there, and (d) for $k$ shows that $F$ satisfies the hypotheses of Lemma~\ref{lem:prop}. Therefore $(\log H)''\le0$ and $(\log H)'''\ge0$ on $[m,\infty)$.

Lemma~\ref{lem:tilt} with $\phi=\log H$ and $\tau=\theta-s$ gives (b) for $k+1$. Its proof also shows $H'>0$ on $(-\infty,m)$, so every $x\ge0$ with $(\log h_{k+1})'(x)\le\theta$, that is $H'(x)\le0$, lies in $[m,\infty)$; this is (d). The differentiability in (d) follows from $H''=c^2H-2cF$.\qed

\section{Proof of Theorem~\ref{thm:B}}\label{sec:proof}

Assume first that $B<1$, so that $0<r_i<1$ for all $i$. Let $I_+$ be the set of $i$ with $r_i\ge\frac12$, let $I_-$ be its complement, and put $A=\mathop{*}_{i\in I_+}g_{r_i,w_i}$ and $C=\mathop{*}_{i\in I_-}g_{1-r_i,w_i}$. Then $g_{r_1,w_1}*\dots*g_{r_n,w_n}=A*\check C$. If $I_+$ and $I_-$ are non-empty, $A$ and $C$ are right-skewed by Proposition~\ref{prop:co} and Lemma~\ref{lem:two} gives $\norm{A*\check C}\ge\norm{A*C}$; if one of them is empty this is trivial. With $r_i'=\max(r_i,1-r_i)\in[\frac12,B]$ we have shown
\[
 \norm{g_{r_1,w_1}*\dots*g_{r_n,w_n}}\ge\norm{g_{r_1',w_1}*\dots*g_{r_n',w_n}} .
\]
Now replace $r_1',\dots,r_n'$ by $B$ one after the other. At each step the convolution of the remaining $n-1$ factors, some of them already having split $B$, is right-skewed by Proposition~\ref{prop:co}, and Lemma~\ref{lem:rotation} with $b=B$ shows that the supremum does not increase. (For $n=1$ both norms are $1/w_1$.) For four factors of which two lean to each side, say, the first step turns $A*\check C$ into $A*C$ with two-factor kernels $A$ and $C$; only then are single splits moved, and a three-factor kernel of mixed orientation never occurs.

In the general case let $n\ge2$ and for $0<\varepsilon<1$ replace $r_i$ by $(1-\varepsilon)r_i+\frac\varepsilon2$ and $B$ by $(1-\varepsilon)B+\frac\varepsilon2$. The hypotheses are preserved and all parameters lie in $(0,1)$. By dominated convergence $r\mapsto g_{r,w}$ is continuous from $[0,1]$ to $L^1(\R)$, and $\norm{g_{r,w}}=1/w$. If $p_1,\dots,p_n$ and $p_1',\dots,p_n'$ are probability densities bounded by $L$, then
\begin{equation}\label{eq:telescope}
 p_1*\dots*p_n-p_1'*\dots*p_n'=\sum_{i=1}^n p_1'*\dots*p_{i-1}'*(p_i-p_i')*p_{i+1}*\dots*p_n ,
\end{equation}
and every summand has supremum norm at most $L\,\lVert p_i-p_i'\rVert_{L^1}$. Hence both sides of \eqref{eq:B} are limits of the corresponding quantities as $\varepsilon\to0$.\qed

\section{The obstruction at three factors}\label{sec:fail}

\begin{proof}[Proof of Proposition~\ref{prop:fail}]
A direct computation gives
\[
 (g_{1/10,1}*g_{1/10,1})(x)=\begin{cases}(\frac9{50}+x)e^{-10x},&x\ge0,\\[2pt](\frac9{50}-x)e^{10x/9},&x<0,\end{cases}
\]
and $h$ is the solution of $h'+h=g_{1/10,1}*g_{1/10,1}$ that vanishes at $-\infty$:
\begin{equation}\label{eq:closed}
 h(x)=\begin{cases}\frac{10000}{29241}\,e^{-x}-\bigl(\frac{131}{4050}+\frac x9\bigr)e^{-10x},&x\ge0,\\[2pt]
 \frac9{19}\bigl(\frac{621}{950}-x\bigr)e^{10x/9},&x<0.\end{cases}
\end{equation}
With $c=\frac{621}{950}$ we have $c-y=\frac{901}{1000}$. For $u\in\{\frac3{100},\frac1{10}\}$ both $y\pm u$ are negative, and $D_yh(u)$ has the sign of $e^{20u/9}(c-y-u)-(c-y+u)$. This is positive for $u=\frac3{100}$ because $e^{1/15}\ge1+\frac1{15}+\frac1{450}>\frac{931}{871}$, and negative for $u=\frac1{10}$ because $e^{2/9}<\frac{1001}{801}$. For $u=45$ put $z=y+45>0$. Then
\[
 e^{z}D_yh(45)=\tfrac{10000}{29241}-\bigl(\tfrac{131}{4050}+\tfrac z9\bigr)e^{-9z}-\tfrac9{19}\bigl(c-y+45\bigr)e^{-49699/9000},
\]
where the first term exceeds $0.34$, the second is below $0.02$ and the third is below $0.11$.
\end{proof}

Figure~\ref{fig:signs} shows $\ell(u)=\log h(y+u)-\log h(y-u)$, which has the sign of $D_yh(u)$. The mechanism can be read off from \eqref{eq:closed}. The mode of $h$ is $c-\frac9{10}$, and $y$ lies $\frac1{1000}$ to the left of it, so $h'(y)>0$ and $D_yh$ is positive for small $u$. Near the mode $h'''<0$, and the cubic term of $D_yh(u)=2h'(y)u+\frac13h'''(y)u^3+\cdots$ soon makes the difference negative: close to its mode the kernel is skewed to the left, like its two factors $g_{1/10,1}$. Far out the right tail $e^{-x}$, which comes from the single factor $g_{1,1}$, dominates the left tail $|x|e^{-10|x|/9}$, and the difference is positive again.

\begin{figure}[ht]
\centering
\input{figure}
\caption{The kernel $h=g_{1,1}*g_{1/10,1}*g_{1/10,1}$. Left and middle: $\ell(u)=\log h(y+u)-\log h(y-u)$ for $y=-\frac{4699}{19000}$ on two scales; the sign pattern is $+,-,+$. Right: the supremum of $h*g_{r,1}$ as a function of $r$.}\label{fig:signs}
\end{figure}

The right panel shows $r\mapsto\norm{h*g_{r,1}}$ for the same kernel. Numerically, this function increases up to $r\approx0.607$; by Lemma~\ref{lem:rotation} it would have to decrease on $[\frac12,1]$ if $h$ had property (R). Its minimum over any interval is nevertheless attained at an end point, as Theorem~\ref{thm:end} asserts.

\section{End points for arbitrary log-concave densities}\label{sec:end}

We prove Theorem~\ref{thm:end} by showing that for positive, continuously differentiable $h$ and every $\lambda\in\R$ every critical point of $(x,r)\mapsto e^{\lambda r}(h*g_{r,w})(x)$ is a non-degenerate maximum; quasi-concavity of $r\mapsto e^{\lambda r}\norm{h*g_{r,w}}$ for all $\lambda$ is log-concavity of $r\mapsto\norm{h*g_{r,w}}$, and the general case follows by approximation. The claim on critical points reduces to an inequality between the first three moments of a log-concave weight on a half line and its slope at the origin.

\subsection{A moment inequality}
For $b<1$ let
\begin{equation}\label{eq:alpha}
 J(b)=\int_0^1\frac{u(1-u)}{1-bu}\dd u,\qquad \alpha_0(b)=\tfrac12+bJ(b)=\int_0^1\frac{1-u}{1-bu}\dd u .
\end{equation}
Both functions are increasing, and $J>0$. The number $\alpha_0(b)$ is the mean of the weight $e^{-bT}\mathbf 1_{[0,t]}(T)$ whose length $t$ is chosen such that its mass is $1$, as one sees by taking the mass of $[0,T]$ as a new variable. If $0<\rho(T)\le e^{-bT}$ on $[0,\infty)$ and $\int\rho=1$, then
\begin{equation}\label{eq:bathtub}
 \int_0^\infty T\rho\dd T>\alpha_0(b),
\end{equation}
because the cut-off weight has its mass as far to the left as possible.

\begin{lemma}\label{lem:moment}
Let $\rho$ be a positive, continuous, log-concave function on $[0,\infty)$ with $\rho(0)=1$ and $\int\rho=1$, let $b\in\R$ be such that $\rho(T)\le e^{-bT}$ for all $T$, and let $\alpha=\int T\rho$. Then $b\le1$ and $\alpha\le1$. If $b=1$ or $\alpha=1$, then $\rho(T)=e^{-T}$. If $b<1$, then
\begin{equation}\label{eq:Phi}
 \int_0^\infty T^2\rho\dd T\ \le\ \alpha^2+2\alpha-1-\frac{(1-\alpha)^2}{1-b}+2(1-b)J(b).
\end{equation}
\end{lemma}

\begin{proof}
The statements on $b$ follow from $1=\int\rho\le\int_0^\infty e^{-bT}\dd T$. As $\log\rho+T$ is concave and vanishes at $0$, $\rho-e^{-T}$ changes sign at most once, from $+$ to $-$. Its integral is $0$, so $\int T(\rho-e^{-T})\le0$, with equality only if $\rho=e^{-T}$. For $\rho=e^{-T}$ and $b<1$ the right side of \eqref{eq:Phi} is $2+2(1-b)J(b)>2=\int T^2\rho$. Let now $b<1$ and $\alpha<1$.

\emph{Two-piece weights.} For $t\ge0$ and $y>0$ with $by<1$ let $\rho_*(T)=e^{-bT}$ for $T\le t$ and $\rho_*(T)=e^{-bt-(T-t)/y}$ for $T>t$. The condition $\int\rho_*=1$ determines $y$ as a continuous function of $t$, which decreases from $y=1$ at $t=0$ to $y=0$ at the length of the cut-off weight. The mean of $\rho_*$ then varies from $1$ to $\alpha_0(b)<\alpha<1$. Hence some $\rho_*$ has mass $1$ and mean $\alpha$. The function $\log\rho_*-\log\rho$ is non-negative on $[0,t]$ and convex on $[t,\infty)$. So there are $s_1\le s_2$ such that $(T-s_1)(T-s_2)(\rho_*-\rho)(T)\ge0$ for all $T$, and integration gives $\int T^2\rho\le\int T^2\rho_*$. (If $\rho_*-\rho$ changed sign only once, it would vanish identically, the first two moments being equal.)

\emph{Moments.} We have $-\rho_*'=b\rho_*$ on $[0,t)$ and $-\rho_*'=\rho_*/y$ on $(t,\infty)$. Integrating $(T^j\rho_*)'$ for $j=0,1,2$ we obtain, with $\delta=e^{-bt}$ and $S_*=\int T^2\rho_*$,
\begin{equation}\label{eq:abc}
 \delta(1-by)=1-b,\quad(1-b)(t+y)=1-b\alpha,\quad bS_*+(1-b)\bigl((t+y)^2+y^2\bigr)=2\alpha .
\end{equation}
Since $\delta\le1$ for $b>0$ and $\delta\ge1$ for $b<0$, the first relation shows $y\le1$; for $b=0$ this is clear from the second one. Put $\varpi(z)=-z-\log(1-z)$. Taking logarithms in the first relation and inserting $t$ from the second, we get, for $b\ne0$,
\begin{equation}\label{eq:varpi}
 \varpi(by)=\varpi(b)-\frac{b^2(1-\alpha)}{1-b}=\frac{b^2}{1-b}\bigl(\alpha-\alpha_0(b)\bigr),
\end{equation}
where the second equality is the first one for the cut-off weight, for which $y=0$.

\emph{Conclusion.} The function $\frac{z^2}{2(1-z)}-\varpi(z)$ vanishes at $0$ and has the derivative $\frac{z^2}{2(1-z)^2}$, so it has the sign of $z$. We take $z=by$. If $b>0$, then $1-by\ge1-b$, and \eqref{eq:varpi} gives $y^2\ge2(\alpha-\alpha_0(b))$; if $b<0$, then $1-by\le1-b$ and $y^2\le2(\alpha-\alpha_0(b))$. Denote the right side of \eqref{eq:Phi} by $\Psi$. Eliminating $t$ from \eqref{eq:abc} one finds
\[
 b(\Psi-S_*)=(1-b)\bigl(y^2-2(\alpha-\alpha_0(b))\bigr),
\]
which proves the claim for $b\ne0$. If $b=0$, then $t+y=1$, $y^2=2\alpha-1$, $S_*=\frac13+y^2+\frac23y^3$ and $\Psi=2y^2+\frac13$, and the claim follows from $y\le1$.
\end{proof}

\subsection{Critical points of tilted convolutions}
By scaling we may assume $w=1$. Let $h$ be positive, log-concave, integrable and continuously differentiable with bounded $h'$, and for $x\in\R$, $0<r<1$ and $\lambda\in\R$ let $K(x,r)=(h*g_{r,1})(x)$ and $K_\lambda(x,r)=e^{\lambda r}K(x,r)$. By \eqref{eq:layer},
\[
 K(x,r)=\int_0^\infty e^{-T}\int_{x-rT}^{x+(1-r)T}h(s)\dd s\dd T .
\]
Put $\Delta(T)=h(x+(1-r)T)-h(x-rT)$ and $\Delta_1(T)=h'(x+(1-r)T)-h'(x-rT)$, and let $Q_{x,r}$ and $Q_{x,r}^\lambda$ be the quadratic forms of the second derivatives of $K$ and $K_\lambda$ at $(x,r)$. Then
\begin{equation}\label{eq:K}
 \partial_xK=\int_0^\infty\! e^{-T}\Delta\dd T,\quad\ \partial_rK=-\int_0^\infty\! Te^{-T}\Delta\dd T,\quad\ Q_{x,r}(\xi,\eta)=\int_0^\infty\! e^{-T}(\xi-T\eta)^2\Delta_1\dd T .
\end{equation}

\begin{proposition}\label{prop:hess}
If $\partial_xK(x,r)=0$, then $\partial_x^2K(x,r)<0$. If $\partial_xK_\lambda(x,r)=\partial_rK_\lambda(x,r)=0$, then $Q_{x,r}^\lambda$ is negative definite.
\end{proposition}

\begin{proof}
We may assume $h(x)=1$. Put $\sigma=h'(x)$. By log-concavity $h'\le\sigma h$ on $[x,\infty)$ and $h'\ge\sigma h$ on $(-\infty,x]$. Hence $\Delta_1\le\sigma\Delta$, and $\partial_x^2K\le\sigma\,\partial_xK=0$. Equality would imply $h'=\sigma h$ on $\R$, which is impossible for an integrable $h$.

Let now $(x,r)$ be a critical point of $K_\lambda$, $\rho_+(T)=e^{-T}h(x+(1-r)T)$ and $\rho_-(T)=e^{-T}h(x-rT)$. Since $\partial_xK=0$, the two weights have the same mass $\mu_0>0$, and integration by parts gives $K(x,r)=\mu_0$. Let $\mu_1^\pm=\int T\rho_\pm$, $\mu_2^\pm=\int T^2\rho_\pm$, $\bar\mu_1=r\mu_1^++(1-r)\mu_1^-$ and $\bar\mu_2=r\mu_2^++(1-r)\mu_2^-$. Since $\partial_rK=-(\mu_1^+-\mu_1^-)$, criticality of $K_\lambda$ gives $\lambda=(\mu_1^+-\mu_1^-)/\mu_0$, so $e^{-\lambda r}Q_{x,r}^\lambda(\xi,\eta)=Q_{x,r}(\xi,\eta)-\frac{(\mu_1^+-\mu_1^-)^2}{\mu_0}\eta^2$. Integrating by parts in \eqref{eq:K} we find
\begin{equation}\label{eq:hess}
 r(1-r)e^{-\lambda r}Q_{x,r}^\lambda(\xi,\eta)=-\Bigl((1-\mu_0)\xi^2-2(\mu_0-\bar\mu_1)\xi\eta+\Bigl(2\bar\mu_1-\bar\mu_2+\frac{r(1-r)(\mu_1^+-\mu_1^-)^2}{\mu_0}\Bigr)\eta^2\Bigr).
\end{equation}
In particular $\mu_0<1$, by the first part. Log-concavity gives $h(x+u)\le e^{\sigma u}$, hence $\rho_\pm(T)\le e^{-\beta_\pm T}$ with $\beta_+=1-(1-r)\sigma$, $\beta_-=1+r\sigma$ and $r\beta_++(1-r)\beta_-=1$. The weights $\rho_\pm(\mu_0T)$ have mass $1$, means $\alpha_\pm=\mu_1^\pm/\mu_0^2$ and second moments $\mu_2^\pm/\mu_0^3$, and are at most $e^{-b_\pm T}$, where $b_\pm=\mu_0\beta_\pm\le1$ and $rb_++(1-r)b_-=\mu_0$. Put $\bar\alpha=r\alpha_++(1-r)\alpha_-=\bar\mu_1/\mu_0^2$ and $\bar S=r\mu_2^+/\mu_0^3+(1-r)\mu_2^-/\mu_0^3=\bar\mu_2/\mu_0^3$.

Suppose first $b_+<1$ and $b_-<1$. By \eqref{eq:bathtub}, $\alpha_\pm>\alpha_0(b_\pm)=\frac12+b_\pm J(b_\pm)$. Since $J$ is increasing,
\[
 r(\mu_0-b_+)J(b_+)+(1-r)(\mu_0-b_-)J(b_-)=-r(1-r)(b_+-b_-)(J(b_+)-J(b_-))\le0,
\]
and therefore
\begin{equation}\label{eq:J}
 2\bigl(r(1-b_+)J(b_+)+(1-r)(1-b_-)J(b_-)\bigr)\le\frac{2(1-\mu_0)}{\mu_0}\bigl(rb_+J(b_+)+(1-r)b_-J(b_-)\bigr)<\frac{1-\mu_0}{\mu_0}(2\bar\alpha-1).
\end{equation}
Averaging \eqref{eq:Phi} with weights $r$ and $1-r$, using $r\alpha_+^2+(1-r)\alpha_-^2=\bar\alpha^2+r(1-r)(\alpha_+-\alpha_-)^2$, Cauchy--Schwarz $r\frac{(1-\alpha_+)^2}{1-b_+}+(1-r)\frac{(1-\alpha_-)^2}{1-b_-}\ge\frac{(1-\bar\alpha)^2}{1-\mu_0}$ and \eqref{eq:J}, we obtain
\begin{equation}\label{eq:Sbar}
 \bar S<\bar\alpha^2+r(1-r)(\alpha_+-\alpha_-)^2+(2\bar\alpha-1)\Bigl(1+\frac{1-\mu_0}{\mu_0}\Bigr)-\frac{(1-\bar\alpha)^2}{1-\mu_0} .
\end{equation}
If $b_+=1$, then $(1-r)(1-b_-)=1-\mu_0>0$, so $b_-<1$, and Lemma~\ref{lem:moment} gives $\alpha_+=1$ and $\mu_2^+/\mu_0^3=2$. Here $(1-r)\frac{(1-\alpha_-)^2}{1-b_-}=\frac{(1-\bar\alpha)^2}{1-\mu_0}$, while $J(b_-)\le\int_0^1u\dd u=\frac12$ and $2b_-J(b_-)<2\alpha_--1$ give $2\mu_0J(b_-)=2rJ(b_-)+2(1-r)b_-J(b_-)<r+(1-r)(2\alpha_--1)=2\bar\alpha-1$, so \eqref{eq:Phi} for $\rho_-(\mu_0T)$ again yields \eqref{eq:Sbar}; the case $b_-=1$ is symmetric. Clearing denominators in \eqref{eq:Sbar} gives
\[
 (1-\mu_0)\Bigl(2\bar\mu_1-\bar\mu_2+\frac{r(1-r)(\mu_1^+-\mu_1^-)^2}{\mu_0}\Bigr)>(\mu_0-\bar\mu_1)^2,
\]
and the form \eqref{eq:hess} is negative definite.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:end}}
Let first $h$ be as in the preceding subsection, and put $m(r)=\max_xK(x,r)>0$ for $r\in(0,1)$. By Proposition~\ref{prop:hess} and since $K(x,r)\to0$ as $|x|\to\infty$, $K(\,\cdot\,,r)$ has a unique maximiser for every $r\in(0,1)$, and $m$ is continuous. Fix $\lambda\in\R$ and put $m_\lambda(r)=e^{\lambda r}m(r)=\max_xK_\lambda(x,r)$. We claim that $m_\lambda$ has no strict interior minimum, hence is quasi-concave on $(0,1)$. If $m_\lambda(r_2)<\min(m_\lambda(r_1),m_\lambda(r_3))$ for some $r_1<r_2<r_3$, then the minimum of $m_\lambda$ over $[r_1,r_3]$ is attained at an interior point $r_*$. Let $x_*$ be the maximiser of $K_\lambda(\,\cdot\,,r_*)$. If $\partial_rK_\lambda(x_*,r_*)\ne0$, moving $r$ a little to the side on which $K_\lambda(x_*,\,\cdot\,)$ decreases makes $K_\lambda(\,\cdot\,,r)$ smaller than $m_\lambda(r_*)$ near $x_*$, and also away from $x_*$ by quasi-concavity of $K_\lambda(\,\cdot\,,r)$. If $\partial_rK_\lambda(x_*,r_*)=0$, then $(x_*,r_*)$ is a strict local maximum of $K_\lambda$ by Proposition~\ref{prop:hess}, and the same holds for all $r\ne r_*$ near $r_*$. In both cases $m_\lambda(r)<m_\lambda(r_*)$, a contradiction.

For $0<r_0<r_1<1$ and $t\in(0,1)$, take $\lambda=(\log m(r_0)-\log m(r_1))/(r_1-r_0)$, so that $m_\lambda(r_0)=m_\lambda(r_1)$. Quasi-concavity of $m_\lambda$ at $r=(1-t)r_0+tr_1$ gives $e^{\lambda r}m(r)\ge m_\lambda(r_0)$, which is $m(r)\ge m(r_0)^{1-t}m(r_1)^t$.

For a general $h$ let $p_\varepsilon=g_{1/2,\varepsilon}*g_{1/2,\varepsilon}$. The functions $h*p_\varepsilon$ have the properties required above, $\norm{h*p_\varepsilon*g_{r,w}}\le\norm{h*g_{r,w}}$, and $h*p_\varepsilon*g_{r,w}\to h*g_{r,w}$ pointwise as $\varepsilon\to0$. This gives \eqref{eq:end} for $r_0,r_1\in(0,1)$ and $t\in[0,1]$. As $r\mapsto g_{r,w}$ is continuous from $[0,1]$ to $L^1(\R)$ and $h$ is bounded, both sides of \eqref{eq:end} are continuous on $[0,1]$.\qed

\begin{remark}\label{rem:second}
Theorem~\ref{thm:end} yields a second proof of Theorem~\ref{thm:B}. Let $n\ge2$ and $B<1$. Applied to one factor at a time, Theorem~\ref{thm:end} shows that the left side of \eqref{eq:B}, as a function of $(r_1,\dots,r_n)\in[1-B,B]^n$, attains its minimum at a point of $\{1-B,B\}^n$, and there the claim is Lemma~\ref{lem:two} combined with Proposition~\ref{prop:co}. The case $B=1$ follows by the limiting argument of Section~\ref{sec:proof}. Here Lemma~\ref{lem:rotation} is not needed.
\end{remark}

\section{Numerical experiments}\label{sec:numerics}

Independently of the proofs we tried to refute the statements. An $n$-fold convolution of densities $g_{r_i,w_i}$ is, up to sign, a finite sum of residues of $e^{xs}\prod_{i=1}^n(1+r_iw_is)^{-1}(1-(1-r_i)w_is)^{-1}$, that is, of polynomials times exponentials, and for rational parameters the coefficients, repeated poles included, are computed exactly. The mode is enclosed by a sign change of the derivative. The searches evaluate the same formula in $220$-bit arithmetic; the extremal configurations of the first three were re-evaluated with $80$ significant digits. They combine random sampling (equal scales, hierarchies $w_1\ll w_2\approx w_3\ll w_4$, splits near $0$, $\frac12$ and $1$, and neighbourhoods of the kernel of Proposition~\ref{prop:fail}) with differential evolution and the Nelder--Mead method. Table~\ref{tab:num} summarises them. No proof depends on them.

\begin{table}[ht]
\small
\begin{tabular}{@{}lrl@{}}
\toprule
question & evaluations & result\\
\midrule
Can \eqref{eq:B} fail for $B=1$ and $n=4,5,6$? & 122\,618 & no\\
Can \eqref{eq:B} fail for $B<1$, two large factors leaning right, two small ones left? & 72\,971 & no\\
Can $r\mapsto\norm{h*g_{r,w}}$ have an interior minimum for a three-factor kernel $h$? & 78\,535 & no\\
Do Theorem~\ref{thm:B}, Lemmas~\ref{lem:two}, \ref{lem:rotation} and (b), (d) in Section~\ref{sec:co} hold for random $r_i,w_i$? & 37\,500 & yes\\
Do Lemma~\ref{lem:moment} and Theorem~\ref{thm:end} hold for random piecewise log-linear functions? & 19\,560 & yes\\
\bottomrule
\end{tabular}
\medskip
\caption{Summary of the searches ($331\,184$ evaluations of a norm, of \eqref{eq:hess}, or of an instance of a statement); ``yes'' and ``no'' mean up to rounding errors.}\label{tab:num}
\end{table}

\section{The formal proof}\label{sec:formal}

Densities are functions $\R\to\R$; \texttt{LCDensity f} states that $f\ge0$, $\int f=1$ and $f(x)^af(y)^b\le f(ax+by)$ for $a,b\ge0$, $a+b=1$. Convolution is Mathlib's, the norm is \texttt{eLpNorm f $\top$ volume}, and $M_i$ is its value; it is proved, not assumed, that $M_i<\infty$. Table~\ref{tab:formal} gives the correspondence. The file \texttt{Restated.lean} contains Theorems~\ref{thm:main}, \ref{thm:B}, \ref{thm:end} and Proposition~\ref{prop:fail} once more, formulated without any definition of the development.

\begin{table}[ht]
\small
\begin{tabular}{@{}lll@{}}
\toprule
statement & Lean name & module\\
\midrule
Theorem~\ref{thm:main} & \texttt{reverse\_min\_entropy} & \texttt{Theorem}\\
sharpness; $n=4$ written out & \texttt{sharp}; \texttt{reverse\_min\_entropy\_four} & \texttt{Sharp}\\
Theorem~\ref{thm:B}; case $B=1$ & \texttt{asymmetric\_laplace\_bound}; \texttt{exponential\_bound} & \texttt{Final}\\
Proposition~\ref{prop:fail} & \texttt{three\_signs}, \texttt{not\_RW\_h3} & \texttt{FailureR}\\
Theorem~\ref{thm:end}; end-point form & \texttt{endpoint\_log\_concave}; \texttt{endpoint\_min} & \texttt{Endpoint}\\
Lemma~\ref{lem:quantile}; Lemma~\ref{lem:replace} & \texttt{quantile}; \texttt{compare} & \texttt{Theorem}; \texttt{Compare}\\
Lemma~\ref{lem:two}; Lemma~\ref{lem:rotation} & \texttt{two\_kernel}; \texttt{rotation} & \texttt{TwoKernel}; \texttt{Layer}\\
Lemma~\ref{lem:sm} & \texttt{RW.sm}, \texttt{sm\_right} & \texttt{Reflect}\\
Lemma~\ref{lem:prop}, Steps 1--3; Step 4 & \texttt{Chain.third\_nonneg}; \texttt{SrcOn.region} & \texttt{Third}; \texttt{Region}\\
Lemma~\ref{lem:tilt} & \texttt{Prof.chord}, \texttt{Prof.tilt} & \texttt{Tilt}\\
Proposition~\ref{prop:co} & \texttt{Kern.step}, \texttt{skew\_of\_right} & \texttt{Step}; \texttt{Assembly}\\
Lemma~\ref{lem:moment} & \texttt{moment\_lemma} & \texttt{EndLemma}\\
Proposition~\ref{prop:hess} & \texttt{Sm.gap\_neg}, \texttt{Sm.neg\_def\_tilt} & \texttt{EndCritical}\\
\bottomrule
\end{tabular}
\medskip
\caption{Statements and their formal counterparts.}\label{tab:formal}
\end{table}

The formal proofs follow the text. All declarations depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The modules were replayed with \texttt{leanchecker}, and the main theorems with all their dependencies were checked independently with \texttt{nanoda}. Not formalised are Remarks~\ref{rem:orientation}, \ref{rem:midpoints} and~\ref{rem:second}, the examples, explicit values and comparisons given in the introduction and in the discussion of Figure~\ref{fig:signs}, the numerical experiments, and the standard fact that the density of a sum of independent variables is the convolution of their densities.

\section{Two questions}

\noindent(1) \emph{Equality.} For $n\ge2$ we expect equality in \eqref{eq:main} only if, up to translations and one common reflection, $f_i=e_i$ for all $i$. For smooth positive $h$, Proposition~\ref{prop:hess} prevents any interior minimum of $m_\lambda$, so \eqref{eq:end} is strict whenever $r_0\ne r_1\in(0,1)$ and $0<t<1$ (unlike the uniform case, where equality holds identically), but the limiting arguments in Sections~\ref{sec:proof} and~\ref{sec:end} lose strictness at the boundary.

\smallskip
\noindent(2) \emph{Other entropies.} The identity \eqref{eq:identity} is tied to the supremum norm. Is there a counterpart of Theorem~\ref{thm:main} for R\'enyi entropies of finite order, with unequal entropies of the summands?

\subsection*{Code and acknowledgments}
Generative AI tools (ChatGPT and Claude) assisted with proof exploration, Lean~4 formalisation, numerical checks and manuscript drafting; every theorem and dependency in the formalisation is machine-verified from the standard Lean~4 axioms and all mathematical arguments have been reviewed by the author, who takes full responsibility for the paper. The formalisation (\texttt{Restated.lean}, audit and reproduction scripts) is available at:

\smallskip
\noindent\url{https://github.com/jpdonie/logconcave-n4}

\end{document}

%% file: figure.tex
\begin{tikzpicture}[font=\footnotesize]
\begin{scope}[xshift=0.00cm]
\draw[gray!60,line width=0.3pt] (0,1.750) -- (4.000,1.750);
\draw[line width=0.4pt] (0,2.800) -- (0,0) -- (4.000,0);
\draw[line width=0.4pt] (0.000,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$0$};
\draw[line width=0.4pt] (1.212,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$0.02$};
\draw[line width=0.4pt] (2.424,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$0.04$};
\draw[line width=0.4pt] (3.636,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$0.06$};
\draw[line width=0.4pt] (0,0.000) -- ++(-0.07,0) node[left,inner sep=2pt] {$-10$};
\draw[line width=0.4pt] (0,0.875) -- ++(-0.07,0) node[left,inner sep=2pt] {$-5$};
\draw[line width=0.4pt] (0,1.750) -- ++(-0.07,0) node[left,inner sep=2pt] {$0$};
\draw[line width=0.4pt] (0,2.625) -- ++(-0.07,0) node[left,inner sep=2pt] {$5$};
\draw[line width=0.9pt,line join=round] plot coordinates {(0.000,1.750) (0.061,1.793) (0.182,1.879) (0.303,1.964) (0.424,2.047) (0.545,2.127) (0.667,2.204) (0.788,2.276) (0.909,2.344) (1.030,2.405) (1.152,2.461) (1.273,2.509) (1.394,2.549) (1.515,2.580) (1.636,2.601) (1.758,2.612) (1.879,2.613) (2.000,2.601) (2.121,2.576) (2.242,2.538) (2.364,2.486) (2.485,2.419) (2.606,2.336) (2.727,2.237) (2.848,2.120) (2.970,1.985) (3.091,1.831) (3.212,1.658) (3.333,1.464) (3.455,1.249) (3.576,1.012) (3.697,0.752) (3.818,0.469) (3.939,0.161)};
\fill (3.150,1.750) circle (1.3pt) node[above right,inner sep=3.5pt] {$0.052$};
\node[below] at (2.000,-0.42) {$u$};
\node[above] at (2.000,2.850) {$10^5\,\ell(u)$, small $u$};
\end{scope}
\begin{scope}[xshift=5.35cm]
\draw[gray!60,line width=0.3pt] (0,1.300) -- (4.000,1.300);
\draw[line width=0.4pt] (0,2.800) -- (0,0) -- (4.000,0);
\draw[line width=0.4pt] (0.000,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$0$};
\draw[line width=0.4pt] (1.304,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$15$};
\draw[line width=0.4pt] (2.609,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$30$};
\draw[line width=0.4pt] (3.913,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$45$};
\draw[line width=0.4pt] (0,0.300) -- ++(-0.07,0) node[left,inner sep=2pt] {$-1$};
\draw[line width=0.4pt] (0,1.300) -- ++(-0.07,0) node[left,inner sep=2pt] {$0$};
\draw[line width=0.4pt] (0,2.300) -- ++(-0.07,0) node[left,inner sep=2pt] {$1$};
\draw[line width=0.9pt,line join=round] plot coordinates {(0.000,1.300) (0.043,1.196) (0.087,0.965) (0.130,0.787) (0.174,0.654) (0.217,0.550) (0.261,0.468) (0.304,0.403) (0.348,0.351) (0.391,0.310) (0.435,0.277) (0.478,0.251) (0.522,0.231) (0.565,0.217) (0.609,0.207) (0.652,0.201) (0.696,0.199) (0.739,0.200) (0.783,0.204) (0.826,0.210) (0.870,0.219) (1.000,0.256) (1.130,0.309) (1.261,0.373) (1.391,0.447) (1.522,0.528) (1.652,0.617) (1.783,0.711) (1.913,0.810) (2.043,0.913) (2.174,1.020) (2.304,1.130) (2.435,1.244) (2.565,1.360) (2.696,1.478) (2.826,1.599) (2.957,1.722) (3.087,1.846) (3.217,1.972) (3.348,2.100) (3.478,2.230) (3.609,2.360) (3.739,2.492) (3.870,2.625) (3.913,2.670)};
\fill (2.499,1.300) circle (1.3pt) node[above left,inner sep=3.5pt] {$28.7$};
\node[below] at (2.000,-0.42) {$u$};
\node[above] at (2.000,2.850) {$\ell(u)$};
\end{scope}
\begin{scope}[xshift=10.90cm]
\draw[line width=0.4pt] (0,2.800) -- (0,0) -- (4.000,0);
\draw[line width=0.4pt] (0.000,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$0$};
\draw[line width=0.4pt] (2.000,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$0.5$};
\draw[line width=0.4pt] (4.000,0) -- ++(0,-0.07) node[below,inner sep=2pt] {$1$};
\draw[line width=0.4pt] (0,0.200) -- ++(-0.07,0) node[left,inner sep=2pt] {$0.25$};
\draw[line width=0.4pt] (0,1.200) -- ++(-0.07,0) node[left,inner sep=2pt] {$0.26$};
\draw[line width=0.4pt] (0,2.200) -- ++(-0.07,0) node[left,inner sep=2pt] {$0.27$};
\draw[line width=0.9pt,line join=round] plot coordinates {(0.000,0.245) (0.100,0.419) (0.200,0.588) (0.300,0.751) (0.400,0.907) (0.500,1.056) (0.600,1.199) (0.700,1.335) (0.800,1.465) (0.900,1.587) (1.000,1.703) (1.100,1.811) (1.200,1.913) (1.300,2.007) (1.400,2.094) (1.500,2.173) (1.600,2.245) (1.700,2.309) (1.800,2.366) (1.900,2.414) (2.000,2.455) (2.100,2.488) (2.200,2.512) (2.300,2.528) (2.400,2.534) (2.500,2.532) (2.600,2.521) (2.700,2.501) (2.800,2.470) (2.900,2.430) (3.000,2.380) (3.100,2.318) (3.200,2.246) (3.300,2.163) (3.400,2.068) (3.500,1.961) (3.600,1.841) (3.700,1.710) (3.800,1.565) (3.900,1.408) (4.000,1.238)};
\fill (2.428,2.535) circle (1.3pt) node[below=9pt,inner sep=3.5pt] {$r=0.607$};
\node[below] at (2.000,-0.42) {$r$};
\node[above] at (2.000,2.850) {$\lVert h*g_{r,1}\rVert_\infty$};
\end{scope}
\end{tikzpicture}%